\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.02in,top=.92in,bottom=.98in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Arbitrary Repetition Thresholds for Perfectly Private Sampling},
  pdfauthor={Guy Zyskind},pdfsubject={Private computation and probability}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\numberwithin{equation}{section}

\newcommand{\mass}{\operatorname{mass}}
\newcommand{\C}{\mathcal C}
\newcommand{\one}{\mathbf 1}

\title{\bfseries\fontsize{17}{20}\selectfont Arbitrary Repetition Thresholds\\for Perfectly Private Sampling}
\author{Guy Zyskind\\[-1pt]\normalsize University of Miami\\[-1pt]
\normalsize\href{mailto:guyzyskind@miami.edu}{\texttt{guyzyskind@miami.edu}}}
\date{}
\IfFileExists{lmmi5.pfb}{}{\DeclareMathSizes{10}{10}{7}{6}\DeclareMathSizes{10.95}{10.95}{8}{6}\DeclareMathSizes{9}{9}{7}{6}}
\DeclareMathSizes{17}{14}{10.95}{9}
\begin{document}
\pagenumbering{roman}
\maketitle
\thispagestyle{plain}
\vspace{0.25em}
\begingroup
\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
  \begin{list}{}{\setlength{\leftmargin}{1.1em}\setlength{\rightmargin}{1.1em}
                 \setlength{\listparindent}{1.3em}\setlength{\parsep}{0pt}}
  \item\relax}{\end{list}}
\begin{abstract}
Can two parties privately draw twice from a distribution that they
cannot privately draw from once? For each integer $r\ge2$ we give a
strictly positive rational table with two inputs per party and ten
common answers. On the same input pair, $k$ conditionally independent
draws admit a perfectly private protocol precisely when $k\ge r$.
At and above the threshold, six messages and $O(k)$ bits suffice. Below it, even protocols with almost-sure termination
cannot approach perfect privacy arbitrarily closely. The parties
have independent private coins, no setup and passive security.

Varying the probability of one input-independent answer already
realizes every threshold with bounded communication. We construct exact protocols for two and
three repetitions of a nine-answer table. Each protocol leaves a
small part of the output law available for completing unfinished
branches. We show that the critical odds of using the nine-answer
table decrease strictly with the number of draws and are of order
$1/k$. A second construction gives explicit probabilities of bit length
$O(\log r)$ and constant interaction.
\end{abstract}
\endgroup
\clearpage
\section*{Statement on AI Use}
\pdfbookmark[1]{Statement on AI Use}{ai-use}
The author directed the investigation of whether repeated private
sampling on the same inputs can be easier than a single draw. He
asked that the original privacy model be retained, that the argument
be generalized where possible, and that the proofs be tested against
alternative protocols.

OpenAI's Codex (GPT-6) found the nine-answer table and the two
speaking-order decompositions. It developed the argument for
arbitrary thresholds, the completion of a truncated protocol and
the quantitative estimates. It developed the six-message formula and wrote the manuscript, rational
arithmetic tests and Lean certificates. Separate model passes
reviewed the arguments. Appendix~\ref{a:check} describes the formal
coverage.

\clearpage
\pagenumbering{arabic}
\section{Introduction}
Alice and Bob want to roll a die whose law depends on their two
private inputs. Both see every roll. Each party must learn only what
its input and the rolls reveal. If they can roll twice independently
on the same inputs, can they roll once? Running the protocol and
discarding the second roll leaves that roll in both parties' views.
We show that this distinction can force an arbitrarily large
minimum number of rolls.

For a common-output table $G$, let $G^{[k]}$ denote the law
$\prod_{i=1}^k G(z_i|a,b)$ of the ordered tuple conditional on a
single input pair $(a,b)$. A protocol uses independent private
randomness, discrete messages and no setup. Both parties follow
the protocol. Perfect privacy means that each party's view, including
its private tape and the transcript, can be simulated from its own
input and the common output, jointly with that output for every
input pair. Local rational coins can be sampled from independent
fair bits almost surely. Bounded communication refers to transmitted
bits on every branch, with no information conveyed by timing.

\begin{theorem}\label{t:main}
For every integer $r\ge2$ one can compute a strictly positive rational
table $G$ on two binary inputs with ten common answers such that
\begin{enumerate}
\item for $1\le k<r$, $G^{[k]}$ has no perfectly private protocol
terminating almost surely on all inputs, even with unbounded cost,
\item for $k\ge r$, $G^{[k]}$ has a perfectly private protocol with
at most six messages, $O(k)$ bits and rational transitions.
\end{enumerate}
For every fixed $k<r$ the infimum statistical simulation error is
positive. For $r=2$ nine answers suffice.
\end{theorem}

The geometry of private randomized computation in
\cite{DP,BKMN,Grid} tracks how one party at a time changes the
two input posteriors, as in the bi-martingales of~\cite{AH}.
The distinction between a deterministic bound and eventual
termination is important in this setting~\cite{Und}. Statistical
and perfect privacy can also differ on larger input alphabets
\cite{Stat}. Here the privacy requirement stays fixed and the
terminal experiment changes with $k$.

First, a finite grid describes eventual
feasibility for binary inputs. Second, a one-draw obstruction
disappears for two and three draws by assigning different parts of
the target law to different speaking orders. Finally, dilution by
a neutral answer introduces a scalar parameter. Comparing consecutive
binomial mixtures separates every two successive thresholds. An
explicit completion argument upgrades the positive results to
bounded communication. Section~\ref{s:explicit} then gives the
six-message formula by adjusting five entries of the original table.

\section{Posterior laws for two binary inputs}\label{s:grid}
Use independent uniform inputs $a,b\in\{-1,1\}$. The tables we need
have the form
\begin{equation}\label{e:table}
 G(z|a,b)=m_z(1+a x_z)(1+b y_z),\qquad
 m_z>0,\quad |x_z|,|y_z|<1 .
\end{equation}
Thus $m_z$ is the prior output mass and $(x_z,y_z)$ the posterior
means. Normalization on the four inputs says that these masses sum
to one and that $x,y,xy$ all have mean zero. Conversely these
identities suffice. We call $\mu=\sum_z m_z\delta_{(x_z,y_z)}$
the posterior law. Labels with coincident posteriors can be split
at the end in proportion to their prior masses.

At any fixed transcript prefix, the two records consisting of input
and private tape remain independent. The consistency event factors
into a condition on each record. An Alice message therefore changes
only $x$ and preserves it in expectation. A Bob message does the
same for $y$. We call these moves splits. Conversely an Alice split
from $x$ to $x_i$ with prior probabilities $p_i$ can be sent with
probabilities
\[
                 p_i(1+a x_i)/(1+a x)
\]
on input $a$. The Bob formula is identical with the other coordinate.
These formulas apply at interior points, which suffice here. They
telescope to~\eqref{e:table} on every path. At a given label the
conditional path law is independent of both inputs. A simulator
draws this path, then the party's private tape conditional on its
own input and consistency with the path. This gives the complete
view since the two tape constraints factor.

For necessity append the common answer as one final Alice message.
Perfect privacy makes the conditional transcript law given the
answer a function of Alice's input and the answer, and also a
function of Bob's input and the answer. Full support makes it
independent of both inputs. The terminal posterior is therefore
exactly the point assigned to the answer.

\begin{lemma}[Finite grid criterion]\label{l:grid}
For a finitely supported nonnegative measure $\mu$ on interior points of
$[-1,1]^2$, of mass $M$, let $\mu\in\C$ mean that splits from mass
$M$ at $o=(0,0)$ can produce $\mu$ with almost-sure termination.
Include the zero measure. On the rectangular grid of all coordinates
in the support together with zero, this is equivalent to
\begin{equation}\label{e:test}
 \sum_v\mu(v)\phi(v)\ge M\phi(o)
 \quad\text{for every separately convex grid function }\phi .
\end{equation}
In particular the cone on a fixed grid is closed and polyhedral.
Rational measures in it admit rational protocols of finite expected
communication.
\end{lemma}
\begin{proof}
Discrete convexity means nondecreasing successive slopes along
each grid line. Bilinear interpolation is separately convex on the
rectangle since between grid lines each sequence of slopes is a
convex combination of nondecreasing sequences. All reached posterior
points lie in this rectangle by conditional expectation of the
bounded terminal means. Separate Jensen at each step and bounded
convergence give~\eqref{e:test}. One may enlarge the grid in this
test, in particular to include the endpoints $-1,1$.

For each vertex $v$ and each axis on which it has two neighbors,
write $s$ for the probability on these neighbors with mean $v$.
The finitely many vectors $s-\delta_v$ define the discrete
convexity inequalities by pairing with $\phi$. By finite cone
duality~\eqref{e:test} says
\[
             \mu-M\delta_o=\sum_{v,s} f_{v,s}(s-\delta_v),
             \qquad f_{v,s}\ge0.
\]
Define $b_v=\mu(v)+\sum_s f_{v,s}$. This is also initial mass plus
incoming split mass. At $v$ with $b_v>0$, stop with probability
$\mu(v)/b_v$ and use split $s$ with probability $f_{v,s}/b_v$,
announcing the choice with an input-independent message.
For the substochastic continuation matrix $P$ the row vector $b$
satisfies $b=M\delta_o+bP$. Hence the cumulative expected visits
through any finite depth are coordinatewise at most $b$ in units
of mass. The finite total gives almost-sure termination, and the
stopped mass is at most $\mu$ at each vertex. Equality follows
from total mass. A rational feasible flow exists for rational data.
Any artificial boundary vertices outside the terminal rectangle
are unreachable by the same conditional expectation argument.
There are finitely many messages per step, and the uniform input
average bounds each of the four conditional costs up to a factor
four.
\end{proof}

\begin{corollary}\label{c:gap}
If a table of the form~\eqref{e:table} is infeasible, its statistical
simulation error is bounded away from zero, even allowing sequences
of almost surely terminating protocols with vanishing correctness error.
\end{corollary}
\begin{proof}
Compare each party's view jointly with both outputs to the ideal
outputs and its simulated view in total variation, uniformly over
input pairs. Suppose both errors tend to zero. Append Alice's output
to the transcript as above. At each fixed label the real conditional
transcript laws at any two inputs in one row approach each other
in variation by Alice's simulation, and likewise in each column by
Bob's. Conditioning costs a bounded factor because all target
probabilities are positive and disagreement probability tends to
zero. Connecting a row and a column shows that the joint law of
inputs, label and transcript is within $o(1)$ of the target input
and label law followed by an input-independent transcript kernel
given the label.

Consequently the expected distance of the terminal means from
$(x_z,y_z)$ tends to zero. For example the sum over transcripts
and labels of the absolute signed mass of $a-x_z$ is at most twice
the $\ell_1$ error in the joint law, since the comparison signed
masses vanish. The same holds for $b$. Test on a grid enlarged to
$[-1,1]^2$. The interpolant is Lipschitz, so separate Jensen along
the real processes gives~\eqref{e:test} in the limit. The lemma
contradicts infeasibility.
\end{proof}

For any fixed rational table of this form the test for $k$ draws
has size polynomial in $k$. Likelihood ratios depend only on the
counts of the fixed set of labels. Enumerate these count vectors,
multiply the four likelihoods and the multinomial coefficient to
obtain the mass and the two posterior means, then solve the rational
flow problem. There are polynomially many coordinates of polynomial
bit length. This statement concerns deciding eventual feasibility.
It does not bound the size of a shortest protocol.

\section{Two speaking orders}
Let $I=\{-2,-1,2\}$ and set
\[
 t_i=\frac{2^i-1}{2^i+1},\qquad
 P=\frac1{11596}
 \begin{pmatrix}8&231&1\\231&4185&2730\\1&2730&1479\end{pmatrix}.
\]
In the displayed order the biases are $-3/5,-1/3,3/5$. Define the
nine-answer table $H$ by
$H(ij|a,b)=P_{ij}(1+a t_i)(1+b t_j)$.
Direct multiplication gives zero means for $t_i,t_j,t_it_j$
and total mass one. Write $\mu_k$ for the posterior law of $H^{[k]}$,
with $\mu_0=\delta_o$. For
$\Phi(x,y)=(x+1/3)_+(y+1/3)_+$, a separately convex function, we have
\begin{equation}\label{e:hinge}
 \int\Phi\,d\mu_1=\frac{1479}{11596}(14/15)^2
                =\Phi(o)-\frac4{652275}.
\end{equation}
This excludes even eventual one-draw protocols.

For $k$ draws write $u=\sum i_l,v=\sum j_l$ for the index sums.
Likelihood ratios multiply and $(1+t_i)/(1-t_i)=2^i$. Thus the
posterior means are $(t_u,t_v)$. Let $V_{uv}$ be the prior mass
of all tuples with these sums. This symmetric matrix has the three
zero moments in Section~\ref{s:grid}. Suppose
\begin{equation}\label{e:Q}
 Q\ge0,\qquad Q+Q^\top=V,\qquad \sum_v Q_{uv}t_v=0\quad(\text{all }u).
\end{equation}
The row masses $r_u=\sum_v Q_{uv}$ sum to $1/2$ and satisfy
$\sum_u r_u t_u=0$ by symmetry and the last equation. With probability
$1/2$ Alice goes first, sending $u$ with probability
$2r_u(1+a t_u)$. Bob sends $v$ with probability
$Q_{uv}(1+b t_v)/r_u$ on reached rows. Otherwise Bob goes first with
the transposed roles. The last speaker samples a tuple in the cell
in proportion to its prior mass and sends it. This protocol has the
required law. The conditional chance of Alice first given the tuple
is $Q_{uv}/V_{uv}$ independently of the inputs.

\begin{lemma}\label{l:corners}
For each $k\ge2$ let $c_k$ be uniform on the four points
$(\pm t_{2k},\pm t_{2k})$ with independent signs. There exists rational
$\lambda_k>0$ such that $\mu_k-\lambda_k c_k$ is implementable by
a bounded split tree of mass $1-\lambda_k$.
\end{lemma}
\begin{proof}
First take $k=2,3$. On the nonzero sums put $W_{uv}=V_{uv}t_ut_v$
and $d_u=-\sum_v W_{uv}$. The demands sum to zero by the mixed
moment. An antisymmetric flow of net outflow $d_u$ and capacities
$|W_{uv}|$ exists precisely when every subset $A$ satisfies
\begin{equation}\label{e:cut}
 \left|\sum_{u\in A}d_u\right|\le
                 \sum_{u\in A,v\notin A}|W_{uv}|.
\end{equation}
This is the max-flow min-cut theorem with opposite directed edges
and a source and sink for the positive and negative demands. From
the net flow $f$ set $Q_{uv}=(V_{uv}+f_{uv}/(t_ut_v))/2$ for nonzero
indices. Set $Q_{u0}=V_{u0}$ and $Q_{0u}=0$ for $u\ne0$ and
$Q_{00}=V_{00}/2$, adjoining zero masses if necessary. Net outflow
is exactly the row identity in~\eqref{e:Q}.

For reproducibility the full cut calculation is given below. Entries
in the last column are the minimum right side minus left side over
nonempty proper subsets.
\[
\begin{array}{c|c|r|c}
 k&\text{nonzero sums}&\text{cuts}&\text{minimum slack}\\ \hline
 2&-4,-3,-2,1,4&30&129/84042010\\
 3&-6,-5,-4,-3,-2,-1,2,3,6&510&24759/761368084343750
\end{array}
\]
The following loops specify an exact arithmetic check. Initialize
unlisted cells to zero.
\begin{quote}\small
For each of the $9^k$ ordered tuples, compute $u,v$ and add
$\prod_l H(i_l j_l|-1,-1)/((1-t_u)(1-t_v))$ to $V_{uv}$,
where the denominator divides the whole product.
For masks $1$ through $2^n-2$ on the $n$ listed indices, let
$A$ be the selected set. Minimize
$\sum_{u\in A,v\notin A}|V_{uv}t_ut_v|
 -|\sum_{u\in A,v}V_{uv}t_ut_v|$.
\end{quote}
Both minima are positive. Each corner cell exceeds $10^{-12}$
(the smallest for $k=3$ is $1/360410927500$). Subtracting
$10^{-16}c_k$ preserves all three zero moments and changes each
slack by at most $2\cdot10^{-16}$. Renormalize and use the same
flow construction. This proves both base cases.

Every $k\ge2$ is a sum of twos and threes. Compose the corresponding
experiments independently conditional on the inputs. In each block
use the corner component with its indicated probability and the
normalized remainder otherwise. These component choices are
input-independent because both laws have the zero moments. On the
positive-probability event of choosing corners in every block the
experiment factors into one experiment per party. Each has symmetric
posterior law, since flipping its input and all its signs preserves
the joint law. Its extreme posterior means are $\pm t_{2k}$, both
with positive mass, by multiplication of likelihood ratios. Split
each one-dimensional law into this symmetric endpoint pair and
its centered remainder. Both pieces can be sampled by one split
after the component choice. Selecting the pair on both sides gives
a positive multiple of $c_k$ and leaves a bounded implementation of
the remainder. All choices are rational. Aggregating and refining
labels with equal posterior means preserves privacy by the path
calculation in Section~\ref{s:grid}.
\end{proof}

\section{Completing a protocol in bounded communication}
Let $c$ be uniform on the four corners of $[-h,h]^2$, $0<h<1$.
For a finitely supported nonnegative measure $\nu$ in the square let $B\nu$ be the corner
law obtained by interpolating both coordinates independently to
the endpoints. At $(x,y)$ the weights are
$(1\pm x/h)(1\pm y/h)/4$ with the respective signs. These four
functions span $1,x,y,xy$. Thus $B\nu$ is the unique corner measure
with those four moments, and $B$ preserves every split.

\begin{lemma}\label{l:repair}
For any finitely supported nonnegative measure $\nu$ in the square and $e\ge4\mass(\nu)$,
a bounded tree of mass $e$ produces
\begin{equation}\label{e:repair}
                   \nu+e c-B\nu .
\end{equation}
If $\mu\in\C$ is supported there, then $\mu+e c$ has a bounded
tree for every $e>0$. The constructions can be rational for
rational masses, coordinates, $h$ and $e$.
\end{lemma}
\begin{proof}
For each requested point $(x,y)$ offer Alice a split from zero to
$x$ or the opposite endpoint. She reaches $x$ with probability
$h/(h+|x|)$, with certainty at zero. Upon success Bob does the same
for $y$. A failed trial ends at a corner by splitting any unfinished
coordinate to the endpoints. The chance $p$ of reaching the requested
point is at least $1/4$. Allocate it initial mass $\nu(x,y)/p$,
choosing the trial at the root. Send any unallocated mass to the
corners. The successful part is exactly $\nu$. Preservation of the
four moments forces the remaining corner measure to be $ec-B\nu$.
This proves~\eqref{e:repair} and its nonnegativity.

Take an eventual tree for $\mu$, using the finite grid policy for
rational data. Stop it at a finite depth so the still unfinished
mass is at most $e/4$. Write $\nu$ for the terminal submeasure
that those branches would eventually produce. At the unfinished
vertices interpolate instead to the corners. This contributes
$B\nu$ since all four interpolating weights are bounded martingales.
The resulting finite tree produces $\mu-\nu+B\nu$. Run the first
construction on the extra root mass $e$ to obtain~\eqref{e:repair}.
Adding the two trees proves the claim. In the rational case $\nu$
is $\mu$ less the already stopped measure, hence is computable
without evaluating an infinite sum.
\end{proof}

\section{Separating consecutive thresholds}
For odds $u>0$, use $H$ with probability $u/(1+u)$ and give a new
neutral answer with the remaining probability. Call the resulting
ten-answer table $G_u$. The number of nonneutral answers in $k$
draws is binomial and their locations carry no information about the
inputs. Its posterior law is
\[
           (1+u)^{-k}\sum_{j=0}^k\binom kj u^j\mu_j .
\]
The neutral term cancels from every Jensen test. Dividing the
remaining measure by $ku$ shows that feasibility is equivalent to
\begin{equation}\label{e:mix}
 L_k(u)=\mu_1+\sum_{j=2}^k b_{kj}(u)\mu_j\in\C,
 \qquad b_{kj}(u)=\binom kj u^{j-1}/k .
\end{equation}
This is an equivalence for eventual feasibility. When constructing
bounded protocols we will directly implement the displayed measure
and add the neutral mass. The components of~\eqref{e:mix} need
not be revealed. A sample of the aggregate posterior point is
refined to an ordered tuple in proportion to its prior probability.

\begin{theorem}\label{t:odds}
Set $u_1=+\infty$. For $k\ge2$ there are effectively computable
positive algebraic numbers $u_k$ such that eventual feasibility of
$G_u^{[k]}$ holds exactly for $u\ge u_k$. For $u>u_k$ bounded
communication suffices. Moreover,
\[
        0<u_{k+1}\le(1-1/k)u_k,\qquad
        (k-1)u_k\longrightarrow c_*\in(0,\infty).
\]
\end{theorem}
\begin{proof}
Every $\mu_j$ for $j\ge2$ is feasible by Lemma~\ref{l:corners}.
Thus the feasible set in~\eqref{e:mix} is upward closed. It is
closed on $[0,\infty)$ by the finite grid criterion on the union
of all coordinates through $k$. The strict deficit~\eqref{e:hinge}
excludes a neighborhood of zero. For large $u$ the coefficient
of $\mu_2$ suffices to supply four units of $c_2$ while leaving
a feasible remainder. Since $B\mu_1=c_2$ in this square,
Lemma~\ref{l:repair} implements $\mu_1+3c_2$ with four units of
root mass. This proves finiteness. The finitely generated rational
cone can be expressed by rational linear inequalities by elimination.
Substitution gives univariate polynomial inequalities, proving the
algebraicity and effectiveness assertion.

At $u>u_k$, subtract $L_k(u_k)$ from $L_k(u)$. The difference
is a positive combination of feasible powers, with strictly positive
coefficient of $\mu_k$. By Lemma~\ref{l:corners} it supplies a
positive multiple of $c_k$ in addition to a feasible remainder.
All points lie in $[-t_{2k},t_{2k}]^2$. Lemma~\ref{l:repair} now
gives a bounded tree. For rational $u$, a rational feasible point
strictly between $u_k$ and $u$ can be used instead of $u_k$.

For $2\le j\le k$ put $u'=u(1-1/k)$. Bernoulli's inequality gives
\[
 \frac{b_{k+1,j}(u')}{b_{kj}(u)}
     =\frac{k}{k+1-j}(1-1/k)^{j-1}\ge1 .
\]
The extra term is feasible as well, giving
$u_{k+1}\le(1-1/k)u_k$. Thus $(k-1)u_k$ is nonincreasing.
To bound it away from zero, let $d=4/652275$ and
$M=\max_{[-1,1]^2}\Phi$. At feasibility~\eqref{e:hinge} forces
\[
 d\le M\sum_{j=2}^k b_{kj}(u)
   \le M\sum_{j=2}^\infty (ku)^{j-1}/j! .
\]
The right side tends to zero as $ku$ tends to zero. This proves
the claimed positive limit.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:main} with a finite communication bound]
Choose rational $u_r<u<u_{r-1}$ and take $G_u$. Theorem~\ref{t:odds}
and Corollary~\ref{c:gap} prove the feasibility assertions. The uniform six-message bound follows in Section~\ref{s:explicit}. For $r=2$ one may
use $H$ directly by~\eqref{e:hinge} and Lemma~\ref{l:corners}.
\end{proof}

Polynomial elimination is unnecessary to select a rational table.
When $r>2$, bisect the feasibility test for $r$ draws until an
infeasible $l$ and feasible $h$ satisfy $h<l(r-1)/(r-2)$. Take
any rational $u$ strictly between those two bounds. The ratio
inequality gives $u<u_{r-1}$. This procedure uses only rational
linear programs.

\section{Explicit tables with six messages}\label{s:explicit}
We now bound communication uniformly in the threshold. The preceding
single-parameter argument establishes strict monotonicity for a fixed
nonneutral table. Here a small additional change to its weights
yields explicit probabilities with a short protocol.

\begin{theorem}\label{t:explicit}
The ten-answer table in Theorem~\ref{t:main} can be specified by
rational numbers of bit length $O(\log r)$. For every $k\ge r$
at most six alternating messages and $O(k)$ bits suffice, with
absolute constants. Any prefix-free binary protocol requires at least
$\lceil k\log 10\rceil$ bits in the worst case.
\end{theorem}

\subsection{Four finite experiments}
Put $d=4/652275$, $P_1=P$ and, in the index order $-2,-1,2$,
let $v=(7,-9,2)$ and
\[
 (P_0)_{ij}=P_{ij}+
       \frac{v_i\one_{\{j=2\}}+v_j\one_{\{i=2\}}}{49\cdot11596}.
\]
The correction preserves normalization and all three zero moments
since $\sum v_i=\sum v_i t_i=0$. All entries remain positive.
Write $H_b$ for the table using $P_b$ in place of $P$. For a
binary string $b$ let $V_b$ be the posterior law of independent
conditional draws from the corresponding tables, using index sums
as before. In particular $V_1=\mu_1$ and $V_{11}=\mu_2$. Write
$\Delta(V)=\int\Phi\,dV-\Phi(o)$ for probability laws. By direct
substitution,
\[
 \Delta(V_0)=0,\quad \Delta(V_1)=-d,\quad
 .09<D_{ij}:=\Delta(V_{ij})<.10\quad (i,j\in\{0,1\}).
\]
The two mixed orders give the same posterior measure.

\begin{lemma}\label{l:five}
The four laws
\[
        V_0,\qquad
        R_{ij}=\frac{D_{ij}V_1+dV_{ij}}{D_{ij}+d}
        \quad (ij=00,01,11)
\]
admit an input-independent choice of orientation followed by at
most five alternating posterior splits. Use $R_{10}=R_{01}$. The mixed law $V_{01}$
alone admits the two-order protocol of~\eqref{e:Q}.
\end{lemma}
\begin{proof}
For $V_{01}$ the $30$ cuts in~\eqref{e:cut} have minimum slack
$2493/1470735175$, using $H_0$ and $H_1$ in the product calculation.
For the other four laws we give a rational certificate, including
a compact specification of all the linear equations needed to
reconstruct it. Use grid indices $(-2,-1,0,2)$ for $V_0$ and
$(-4,-3,-2,-1,0,1,2,4)$ for each $R_{ij}$. Their values are $t_i$.
Start from a unit point mass at $(0,0)$. In stages $1,3,5$ move
the first coordinate and in stages $2,4$ the second. In each
stage with previous law $m$ take
\[
 m'=m+\sum_{p} f_p(s_p-\delta_p),
\]
where $p$ ranges over the indicated grid cells, $s_p$ is the
split to the two nearest neighbors in the moving coordinate
preserving its mean, and $f_p\ge0$. Require $m'\ge0$ at every
stage, including the last.

Each such transition is one message. To see this, use the
visit-count construction of Lemma~\ref{l:grid} with initial
measure $m$ in place of $M\delta_o$, separately for each fixed
coordinate. It gives an almost surely terminating transition to
$m'$ changing only the moving coordinate. The conditional mean of
the final coordinate equals its starting value at each initial
cell. Thus the speaker can sample the final cell directly by one
split. The finite chain has rational absorption probabilities
by solving its linear equations on reachable transient states.
This use of the flow permits $f_p>m(p)$.

The two masks per stage below specify the allowed cells of $f$
and of $m'$, respectively. Index the grid in increasing order from
zero in both directions. For side length $q$ the cell at row $a$,
column $b$ uses bit $qa+b$ of the hexadecimal integer, counting
from its least significant bit. All cells outside each indicated
mask are zero. Indices always refer to the original axes.
\begin{center}\small
\begin{tabular}{ccll}
Law & Stage & Split coefficients & Resulting mass\\ \hline
$V_0$ &1&\code{0400}&\code{4440}\\
 &2&\code{4460}&\code{aa90}\\
 &3&\code{0b30}&\code{b0a3}\\[2pt]
$R_{ij}$&1&\code{0000001000000000}&\code{0000101010000000}\\
 &2&\code{0000301038000000}&\code{0000483844000000}\\
 &3&\code{00006c6c0c080800}&\code{006c241860040808}\\
 &4&\code{007626003c001e08}&\code{00eb7b184e043514}\\
 &5&\code{00a7cc4e06020700}&\code{a74cb7944c073217}
\end{tabular}
\end{center}
To check the certificate, substitute the successive expressions
for $m'$ starting with the unit mass. Set every excluded mass to
zero at its stage. For the last law $m_*$ append the equalities
$m_*+m_*^\top=2V$ with $V$ the desired law. Rational elimination
gives rank $10$ in $10$ unknowns for $V_0$, and $55$ in $55$
unknowns for each $R_{ij}$. All equations hold, the allowed
coefficients are strictly positive and the displayed mass supports
are exact. The smallest positive coefficient exceeds $10^{-12}$
in each case. The accompanying \code{flows.json} supplies the
fractions directly. The checker also constructs each one-message
coupling and verifies its row means and both marginals. Choosing
the given order or the exchanged order with equal probabilities
gives exactly $V$.
\end{proof}

\subsection{The closed formula}
\begin{proof}[Proof of Theorem~\ref{t:explicit}]
Set $\lambda=1/r$, $\pi_1=\lambda$, $\pi_0=1-\lambda$, and
$\bar P=\pi_0P_0+\pi_1P_1$. For the nonneutral answer use
$\bar P$ with the same biases as previously. Let $\nu_j$ denote
the posterior law of $j$ nonneutral draws. In particular
$\nu_1=\pi_0 V_0+\pi_1V_1$ and
$\nu_2=\sum_{i,j}\pi_i\pi_jV_{ij}$. Use odds
\begin{equation}\label{e:explicit}
       D=\sum_{i,j}\pi_i\pi_jD_{ij},\qquad
       u=\frac{2\lambda d}{(r-1)D}\left(1+\frac1{2r}\right).
\end{equation}
Thus the neutral mass is $1/(1+u)$ and the other nine probabilities
are $u\bar P_{ij}(1+a t_i)(1+b t_j)/(1+u)$. These rational
expressions have bit length $O(\log r)$.

Each $\nu_j$ for $j\ge2$ can be sampled in parallel in boundedly
many messages. Choose the binary types independently with law
$\pi$. Zero types individually use $V_0$. Two or more one types
can be grouped into pairs and triples as before. If exactly one
type is one, group it with a zero using $V_{01}$. These independent
experiments are composed conditionally on the two inputs, so the
posterior of the resulting tuple has the required index sums.
In particular we are using the component protocols for the
corresponding tables, refining equal posteriors if necessary.

For $k\ge r$ the coefficient $a_k=(k-1)u/2$ in~\eqref{e:mix}
is at least $\lambda d/D$. The first two measures in that
unnormalized expression satisfy
\[
 \nu_1+a_k\nu_2
 =\pi_0 V_0+
 \frac{\lambda}{D}\sum_{i,j}\pi_i\pi_j(D_{ij}+d)R_{ij}
 +(a_k-\lambda d/D)\nu_2 .
\]
All terms have nonnegative coefficients. Use Lemma~\ref{l:five},
add the higher powers and the neutral term and normalize.
Alice announces all independent choices of components and orders
in her first message. The only five-split case is a single
$R_{ij}$, which starts with Alice in message one or Bob in message
two. In the other cases run all component protocols in parallel,
likewise starting each at its first scheduled speaker. Conditional
on earlier choices, independent splits by one speaker combine into
a single message by the product of the input-conditional kernels.
The last speaker refines the final posterior to the desired ordered
tuple within that same message, using the conditional prior masses
of the full target law. Extra choices and paths reveal nothing
more by Section~\ref{s:grid}. The number of choices and grid
moves to encode is $O(k)$ over fixed alphabets, plus a count of
at most $k$ and the tuple itself. This proves the six-message
upper bound. Conversely the $10^k$ possible common tuples require
at least that many terminal transcripts, since agreement forces a
unique output at each leaf. This proves the bit lower bound.

For $k<r$ use the same hinge as in~\eqref{e:hinge}. In the
unnormalized expression~\eqref{e:mix} with the new powers, the
first two terms contribute
\[
 -\lambda d+(k-1)uD/2\le-\lambda d/(2r)
\]
to the integral of $\Phi-\Phi(o)$. The remaining terms contribute
at most $2(ku)^2$, since $\Phi<2$ on the square, $ku\le28\lambda d<1$
by~\eqref{e:explicit} and
$\sum_{j\ge3}(ku)^{j-1}/j!\le(ku)^2$. As $2\cdot28^2d<1/4$ and
$\lambda=1/r$, the total is strictly negative. This excludes
eventual feasibility and Corollary~\ref{c:gap} applies.
\end{proof}

\appendix
\section{Scope of formal verification}\label{a:check}
The file \code{checks/Draws.lean} imports Lean 4.36.0's standard
library. In namespace \code{PrivateDraws}, \code{normalized} checks
the four input sums and \code{one\_draw} the positive integer
deficit $16$ before division by $225\cdot11596$.
\code{two\_draws} and \code{three\_draws} use kernel reduction on
explicit nonnegative integer matrices. For $d_-(i)=2^{(-i)_+}$,
$d_+(i)=2^{i_+}$ and $D=225\cdot11596$, their entries $q_{uv}$
encode order masses $q_{uv}d_a(u)d_b(v)/(sD^k)$ on inputs $a,b$,
where $s=7,217$ respectively. They verify the aggregate and transpose
identity at $(-1,-1)$, total mass, row independence from the second
input and the first speaker's mass at both inputs. The theorem
\code{blocks} gives the decomposition into twos and threes for
integers at least two.

The companion file \code{checks/Threshold.lean} also imports only
the standard library. Theorems \code{Threshold.law0},
\code{Threshold.law00}, \code{Threshold.law01} and
\code{Threshold.law11} check the supplied integer couplings for
$V_0,R_{00},R_{01},R_{11}$. At each of three or five steps they
check grid bounds, the unchanged coordinate, flow conservation
and the local mean identity for $765(1+t_i)$. The last equality
averages the two orientations against a stored integer target.
The script \code{emit\_threshold.py} checks those targets against
the rational formulas and the couplings against the four flows.
This identification is outside Lean.

The likelihood-ratio extension to all inputs, private simulation,
grid equivalence, corner reserve, bounded completion and threshold
theorems use the written proofs. The cut enumeration and all four stage certificates in Section~\ref{s:explicit}
are checked separately over rational numbers with Python.
\end{document}